\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\D}{\mathbb D}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title[Exact relative-norm exponent for $\zeta(5)$]{Weighted Szeg\H{o} estimates and the exact relative-norm exponent for $\zeta(5)$}
\author{Zimo Zhai}
\date{December 2, 2026}
\subjclass[2020]{Primary 11J82; Secondary 11J72, 11M06, 30H10, 31A15}
\keywords{Irrationality exponent, Hankel determinants, weighted polynomials, harmonic measure}
\begin{document}
\begin{abstract}
We determine the exact exponential growth rate of the relative matrix norm in Fauzan's determinant construction for $\zeta(5)$. Matching upper and lower bounds give the variational formula $\rho_*=\min_{R>1}\Phi(R)$, with $\Phi$ defined through an explicit equilibrium measure. The proof combines weighted Szeg\H{o} estimates, a positive-coefficient representation of the signed residue form, and a saddle-point argument. Numerical evaluation gives $\rho_*\approx7.4695829889$ (not interval-certified), while reproducible interval arithmetic certifies $\rho_*<7.469585$. Using Litsey's estimates gives $\mu(\zeta(5))<71.2322$; using Kadlec's improved decay estimate gives $\mu(\zeta(5))<70.9275$, subject to the cited upstream results. We also describe the residue form as a Frobenius pairing on a finite quotient algebra and relate determinant normalization to optimal rational changes of basis. No effective denominator threshold or independent proof of the upstream arithmetic estimates is claimed.
\end{abstract}
\maketitle
\section{Introduction}
For an irrational real number $\xi$, let $\mu(\xi)$ denote the supremum of the exponents $\nu$ such that $|\xi-p/q|<q^{-\nu}$ for infinitely many reduced fractions $p/q$, $q>0$. Fauzan \cite{Fauzan} proves the irrationality of $\zeta(5)$ and gives the upper bound $260$. Giraudin \cite{Giraudin} improves the relative matrix norm bound and obtains $171$. Litsey \cite{Litsey} improves the denominator and determinant decay estimates and obtains $87$.

We keep the same determinant and the two latter estimates. Rather than bounding each residue separately and replacing the external field by its maximum on an interval, we retain the harmonic extension of the field and use a positive-coefficient representation of the signed residue sum. This representation also determines which end of the relative spectrum attains the norm.
\begin{theorem}\label{thm:main}
Using the cited determinant identities and denominator and decay estimates of Fauzan and Litsey, the irrationality exponent of $\zeta(5)$ satisfies
\[
\mu(\zeta(5))\leq\frac{1381873225}{19399572}<71.2322.
\]
In particular, $|\zeta(5)-p/q|>q^{-71.2322}$ for every integer $p$ and all sufficiently large integers $q>0$.
\end{theorem}
\begin{theorem}[Transfer using the reported improved decay bound]\label{thm:kadlec}
Assume the determinant estimates of Litsey used in Theorem~\ref{thm:main} and the decay estimate in \cite[Theorem 4.1]{Kadlec}. Then
\[
\mu(\zeta(5))\leq\frac{13818732250}{194829217}<70.9275.
\]
This is an asymptotic bound, not an effective estimate with a specified denominator threshold.
\end{theorem}
The central analytic result of this paper is Theorem~\ref{thm:normsharp}, which determines the exact exponent for the fixed relative matrix norm, independently of the arithmetic transfer. The numerical inequality used below is certified using interval arithmetic; see the accompanying program \texttt{zeta5\_contour\_verified.py}. Sections~\ref{sec:sharp} and \ref{sec:normsharp} determine the exact exponential rates of the point-evaluation norm and the signed relative matrix norm, respectively.

\section{A weighted polynomial inequality}
The analytic construction below uses the classical Hardy-space/Szeg\H{o} outer-function idea; compare \cite{Szego,ST} for the general orthogonal polynomial and weighted potential-theoretic context. Let $I=[a,b]$, $a<b$, $m=(a+b)/2$, $\ell=(b-a)/2$, and
\[
J(w)=m+\frac{\ell}{2}(w+w^{-1}).
\]
For $z\in\C\setminus I$ let $\omega(z)$ be the unique solution of $J(w)=z$ with $0<|w|<1$. Write $g_I(z)=-\log|\omega(z)|$. For a real continuous function $V$ on $I$, write $H_V$ for its bounded harmonic extension to the complement of $I$, including infinity.
\begin{lemma}\label{lem:hardy}
If $K>0$ and $p$ is a polynomial of degree at most $d$, then, for $z\notin I$ and $w=\omega(z)$,
\begin{equation}\label{eq:hardy}
|p(z)|^2\leq\frac{2\exp(KH_V(z)+2dg_I(z))}{\pi\ell(1-|w|^2)|1-w^2|}\int_I |p(t)|^2 e^{-KV(t)}\dd t.
\end{equation}
\end{lemma}
\begin{proof}
Set $v(\theta)=V(m+\ell\cos\theta)$ and
\[
A(w)=\frac1{2\pi}\int_0^{2\pi}\frac{e^{i\theta}+w}{e^{i\theta}-w}v(\theta)\dd\theta,
\qquad F(w)=w^dp(J(w))e^{-KA(w)/2}(1-w^2)^{1/2}.
\]
The square root is the analytic branch equal to $1$ at zero. The real part of $A$ is the Poisson extension of $v$, and $F$ is bounded and analytic on $\D$. Its radial boundary moduli and the substitution $t=m+\ell\cos\theta$ give
\[
\norm{F}_{H^2}^2=\frac{2}{\pi\ell}\int_I |p(t)|^2e^{-KV(t)}\dd t.
\]
This identity follows from dominated convergence; only the radial modulus, not a boundary value of $A$ itself, is needed. For $F(w)=\sum_{k\geq0}a_kw^k$, Parseval and Cauchy--Schwarz imply
\[
|F(w)|^2\leq\frac{\sum_{k\geq0}|a_k|^2}{1-|w|^2}=\frac{\norm{F}_{H^2}^2}{1-|w|^2}.
\]
Substitution proves \eqref{eq:hardy}.
\end{proof}

\section{Positive coefficients and the relative norm}
Set $\xi=\zeta(5)$, $K=40n$, $N=3n$, $h=37n$, $\alpha=3/40$ and $\lambda=37/40$. Use Fauzan's functional $\mathcal F_X$ and the notation of \cite[Section 2]{Litsey}:
\[
D_j(t)=\prod_{k=1}^j(t+k^2),\qquad
G_K(X)=\left[\mathcal F_X\left(t^{i+j}\frac{D_N(t)^6}{D_K(t)}\right)\right]_{0\leq i,j<h}.
\]
Write $G=G_K(\xi)$ and $M_K=[X]G_K(X)$. These are real symmetric matrices, $G>0$, and $G_K(\xi+x)=G+xM_K$. For $v\in\R^h$ let $q(t)=\sum_{i=0}^{h-1}v_it^i$, $p(t)=q(K^2t)$, $u_j=j/K$, and $A_K=K^{12N-2K+6}$. The moment and residue identities of \cite[Propositions 2.1 and 4.1]{Litsey} give
\begin{align}
 v^TGv&=\int_0^\infty q(y^2)^2\frac{D_N(y^2)^6}{D_K(y^2)}w(y)\dd y,\label{eq:moment}\\
 w(y)&=\frac{(2\pi)^4y^5}{12}\sum_{k\geq1}k^4e^{-2\pi ky},\notag\\
 v^TM_Kv&=A_K\sum_{j=N+1}^K r_j p(-u_j^2)^2,\label{eq:resid}\\
 r_j&=\frac{u_j^4\prod_{s=1}^N(u_s^2-u_j^2)^5}{\prod_{N<k\leq K,\ k\ne j}(u_k^2-u_j^2)}.\notag
\end{align}
Define
\begin{equation}\label{eq:V}
 V(t)=2\pi\sqrt t+\int_0^1\log(t+s^2)\dd s-6\int_0^\alpha\log(t+s^2)\dd s.
\end{equation}
For $I=[a,b]\subset(0,\infty)$, keeping the first term of $w$ and substituting $y=K\sqrt t$ in \eqref{eq:moment} gives
\begin{equation}\label{eq:gram}
v^TGv\geq A_K c_I\int_I p(t)^2e^{-KV(t)}\dd t,\qquad c_I=\frac{(2\pi)^4a^3}{24(1+b)}.
\end{equation}
Indeed, monotonicity of $\log(t+s^2)$ bounds the right Riemann sums below by their integrals, and above by their integrals plus $K^{-1}\log((t+1)/t)$ for the denominator product. The factor $t^2\cdot t/(t+1)$ is at least $a^3/(1+b)$ on $I$.

Put $d=h-1$, $j_K=5N+h+1$, and define
\[
 B_K^{\rm rev}(x)=\frac{\prod_{s=1}^N(1-u_s^2x)^5}{\prod_{j=N+1}^K(1-u_j^2x)},
 \qquad p^\#(x)=x^dp(-1/x).
\]
Write $\norm{p}_K^2=A_K^{-1}v^TGv$ for the positive moment norm in the scaled variable.

\begin{lemma}\label{lem:positive}
For every real polynomial $p$ of degree at most $d$,
\begin{equation}\label{eq:revform}
 -A_K^{-1}v^TM_Kv=[x^{j_K}]B_K^{\rm rev}(x)p^\#(x)^2.
\end{equation}
Both $B_K^{\rm rev}$ and $(1-x)B_K^{\rm rev}$ have nonnegative Taylor coefficients, and every coefficient of $B_K^{\rm rev}$ is positive. In the $\norm{\cdot}_K$-orthonormal polynomial basis with alternating leading signs, the matrix of the form on the right is entrywise nonnegative and primitive. In particular,
\[
 \norm{G^{-1/2}M_KG^{-1/2}}=-\lambda_{\min}(G^{-1/2}M_KG^{-1/2}),
\]
and this extreme eigenvalue is simple and strictly dominates the other eigenvalues in absolute value.
\end{lemma}
\begin{proof}
The residues at $u_j^2$ of
\[
 \mathcal R_K(z)=\frac{z^2\prod_{s=1}^N(z-u_s^2)^5}{\prod_{j=N+1}^K(z-u_j^2)}
\]
are $-r_j$ (since $5N+h-1=52n-1$ is odd). Their sum after multiplication by $p(-z)^2$ is the coefficient of $z^{-1}$ at infinity. The identity
$\mathcal R_K(z)p(-z)^2=z^{j_K-1}B_K^{\rm rev}(1/z)p^\#(1/z)^2$
proves \eqref{eq:revform}. Pair each of the $5N$ numerator factors with a distinct denominator factor other than $(1-x)$, possible since $6N<K$. Every paired quotient has nonnegative coefficients by
\[
 \frac{1-ax}{1-bx}=1+(b-a)\sum_{m\geq1}b^{m-1}x^m\qquad(0\leq a<b\leq1).
\]
The unpaired factor $(1-x)^{-1}$ and the constant coefficient $1$ imply strict positivity of all coefficients of $B_K^{\rm rev}$.

Let $P_i$ be the real orthonormal polynomials of degree $i$ for the scaled moment norm, with positive leading coefficients. Their zeros lie in $(0,\infty)$ by the usual sign-change argument for positive measures. Hence $Q_i=(-1)^iP_i$ has $Q_i^\#$ with nonnegative coefficients and lowest power $x^{d-i}$ with positive coefficient. By polarization of \eqref{eq:revform}, the matrix $C_{ij}=[x^{j_K}]B_K^{\rm rev}Q_i^\#Q_j^\#$ is entrywise nonnegative. Its last row and column are strictly positive, since $j_K>d$. Thus $C^2$ is strictly positive. The matrix $C$ represents $-M_K$ relative to $G$ (both forms were scaled by $A_K^{-1}$), so the spectral assertions follow from the Perron--Frobenius theorem.
\end{proof}

\begin{proposition}\label{prop:rho}
For $R>1$ and any fixed $I=[a,b]\subset(0,\infty)$ define
\begin{align}
T(R)&=6\int_0^\alpha\log(R-s^2)\dd s-\int_0^1\log(R-s^2)\dd s,\notag\\
\Phi_I(R)&=T(R)+2\lambda g_I(-R)+H_V(-R).\label{eq:phi}
\end{align}
Every $\rho>\Phi_I(R)$ satisfies, for all sufficiently large $K=40n$,
\[
\norm{G^{-1/2}M_KG^{-1/2}}\leq e^{\rho K}.
\]
\end{proposition}
\begin{proof}
Use the basis $Q_i$ in Lemma~\ref{lem:positive}. For $p=\sum c_iQ_i$ with $\sum c_i^2=1$, nonnegativity and Cauchy--Schwarz give, at $x=1/R$,
\begin{align*}
 |[x^{j_K}]B_K^{\rm rev}(x)p^\#(x)^2|
 &\leq x^{-j_K}B_K^{\rm rev}(x)\left(\sum_i|c_i|Q_i^\#(x)\right)^2\\
 &\leq R\mathcal R_K(R)\sum_iP_i(-R)^2.
\end{align*}
Here the coefficient extraction uses a formal variable before evaluation at $x=1/R$. The sum is the squared evaluation norm at $-R$ for $\norm{\cdot}_K$. By \eqref{eq:gram} and Lemma~\ref{lem:hardy} it is at most $C_{I,R}e^{K(H_V(-R)+2\lambda g_I(-R))}$ for a constant independent of $K$. Finally, $K^{-1}\log\mathcal R_K(R)\to T(R)$ by Riemann sums. Taking the supremum proves the result.
\end{proof}

\section{Numerical certificate}\label{sec:certificate}
\begin{lemma}\label{lem:num}
For $a=71/10^6$, $b=377/500$ and $R=107/100$, one has $\Phi_I(R)<7.469585$.
\end{lemma}
\begin{proof}
Let $G_0=\operatorname{arcosh}((R+m)/\ell)$ and $r=e^{-G_0}$. Then $g_I(-R)=G_0$ and
\[
H_V(-R)=\frac1\pi\int_0^\pi V(m+\ell\cos\theta)P(\theta)\dd\theta,
\quad P(\theta)=\frac{1-r^2}{1+2r\cos\theta+r^2}.
\]
The integrals in $T$ and $V$ are evaluated by the elementary primitives
\begin{align*}
 J_c^-(R)&=c\log(R-c^2)-2c+\sqrt R\log\frac{\sqrt R+c}{\sqrt R-c},\\
 J_c^+(t)&=c\log(t+c^2)-2c+2\sqrt t\arctan(c/\sqrt t).
\end{align*}
In particular $T=6J_\alpha^-(R)-J_1^-(R)$ and $V=2\pi\sqrt t+J_1^+(t)-6J_\alpha^+(t)$.

For a rigorous quadrature error bound, put $y(\theta)=\sqrt{m+\ell\cos\theta}$ and $v(\theta)=V(y(\theta)^2)$. Since $m\geq\ell$, one has $|y'|\leq\sqrt{\ell/2}<0.44$ and $|y''|\leq\ell/\sqrt a<47.5$. Direct differentiation gives
\[
\frac{\dd}{\dd y}V(y^2)=2\bigl(\pi+\arctan(1/y)-6\arctan(\alpha/y)\bigr).
\]
Its absolute value is at most $4\pi$, and the absolute value of its derivative is at most $2+12/\alpha$. Also $V(0)=-2+12\alpha(1-\log\alpha)$. These bounds give $|v|<16$, $|v'|<6$, $|v''|<630$ on $[0,\pi]$. As $0<r<1/6$, the denominator of $P$ is at least $25/36$ and $|P|\leq36/25$, $|P'|<0.7$, $|P''|<1.4$. It follows that $|(vP)''|<1000$.

For $M=16384$ and $\theta_j=(j+1/2)\pi/M$, the composite midpoint rule therefore gives the rigorous upper bound
\begin{equation}\label{eq:cert}
\Phi_I(R)\leq T(R)+2\lambda G_0+\frac1M\sum_{j=0}^{M-1}v(\theta_j)P(\theta_j)+\frac{1000\pi^2}{24M^2}.
\end{equation}
The midpoint error estimate follows by Taylor expansion on each cell, integrating the linear term to zero and bounding the quadratic remainder. The companion program evaluates the right side with \texttt{mpmath.iv} at 40 decimal digits and checks the upper endpoint against the rational $7469585/10^6$. Outward enclosures (shortened here) are
\[
\begin{array}{ll}
T+2\lambda G_0+\text{midpoint sum}&[7.46958301501621,\ 7.46958301501622],\\
\text{quadrature error bound}&[0.00000153196423,\ 0.00000153196424],\\
\text{right side of \eqref{eq:cert}}&[7.46958454698044,\ 7.46958454698045].
\end{array}
\]
This proves the stated enclosure, using the interval arithmetic implementation for the elementary functions.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}
Let
\[
 S_K=\frac{(K!)^{2h}4^{h-1}}{(N!)^{12h}\prod_{j=1}^{h-1}((2j)!)^2},\qquad F_K(X)=S_K\det G_K(X).
\]
By \cite[Theorems 7.1 and 8.5]{Litsey}, there are positive rational factors $m_K$ such that $P_n=m_KF_K\in\Z[X]$, with
\[
\log m_K\leq\Lambda K^2,\qquad 0<F_K(\xi)\leq e^{-(D-o(1))K^2},
\quad \Lambda=1.288003,\quad D=1.38500086.
\]
By Proposition~\ref{prop:rho} and Lemma~\ref{lem:num}, use $\rho=7.469585$. For any fixed $\eta>0$ and $|t|\leq e^{-(\rho+\eta)K}$, the eigenvalues of $I+tG^{-1/2}M_KG^{-1/2}$ belong to $[1-e^{-\eta K},1+e^{-\eta K}]$ for large $K$. Thus $0<F_K(\xi+t)\leq2F_K(\xi)$, and
\[
0<P_n(\xi+t)\leq e^{-(D-\Lambda-o(1))K^2}.
\]
If $|\xi-p/q|\leq q^{-\nu}$ for arbitrarily large $q$, with $\nu>\lambda\rho/(D-\Lambda)$, choose $c$ and $\eta>0$ such that $\lambda/(D-\Lambda)<c<\nu/(\rho+\eta)$. Set $K=40\lfloor c\log q/40\rfloor$. The positive integer $q^hP_n(p/q)$ then satisfies
\[
1\leq q^{\lambda K}e^{-(D-\Lambda-o(1))K^2}.
\]
Taking logarithms and dividing by $K\log q$ contradicts $c>\lambda/(D-\Lambda)$. Hence the same argument for any admissible decay constant $D>\Lambda$ gives $\mu(\xi)\leq\lambda\rho/(D-\Lambda)$. With Litsey's constant, this is
\[
\mu(\xi)\leq\frac{1381873225}{19399572}<71.2322.
\]
This completes the proof.\qed

\begin{proof}[Proof of Theorem~\ref{thm:kadlec}]
Kadlec \cite[Section 2 and Theorem 4.1]{Kadlec} uses the same parameters $K=40n$, $N=3n$, $h=37n$, the same moment matrix with monomial factors $t^{i+j}$, and the same factor $S_K$. His reported finite-size inequality is
\[
\log F_K(\xi)\leq -D_{\mathrm{new}}K^2+\tfrac{481}{40}K\log K+44.668020K,
\qquad D_{\mathrm{new}}\geq1.3854176085.
\]
Thus it supplies exactly the asymptotic decay hypothesis used above, with $D$ replaced by $1.3854176085$. Keeping Litsey's denominator bound $\Lambda=1.288003$ (rather than importing a further arithmetic improvement), the same proof gives
\[
\mu(\xi)\leq \frac{(37/40)\,7.469585}{1.3854176085-1.288003}
=\frac{13818732250}{194829217}<70.9275.
\]
All numbers in this transfer calculation are rational. The cited decay estimate and its computer certificates have not been independently reproduced in this paper.
\end{proof}

\section{Exponential sharpness of the weighted point bound}\label{sec:sharp}
The preceding proof needs only a fixed explicit interval. We next show why optimizing this interval is essentially the full optimization of the weighted point-evaluation problem. The following results are independent of the numerical certificate and are not used in Theorem~\ref{thm:main}.

For $t>0$, \eqref{eq:V} gives
\begin{equation}\label{eq:stieltjes}
 V'(t)=\int_0^\infty\frac{c(s)}{t+s^2}\dd s,\qquad
 c(s)=\begin{cases}-3,&0<s<\alpha,\\3,&\alpha<s<1,\\2,&s>1.\end{cases}
\end{equation}
For $0<a<b$, set $S_s=\sqrt{(a+s^2)(b+s^2)}$ and
\begin{equation}\label{eq:B}
 B(t)=\lambda+\frac12\int_0^\infty c(s)\left(\frac{S_s}{t+s^2}-1\right)\dd s.
\end{equation}
The integral converges for $t>0$.
\begin{proposition}\label{prop:equil}
There exist $0<a_*<b_*$ such that $B(a_*)=B(b_*)=0$, with $B$ computed using these endpoints. The measure
\[
\dd\nu(t)=\frac{B(t)}{\pi\sqrt{(t-a_*)(b_*-t)}}\dd t\quad(a_*<t<b_*)
\]
is positive, has mass $\lambda$, and for a real constant $C$ satisfies
\begin{equation}\label{eq:EL}
2U_\nu(t)-V(t)=C\quad(t\in[a_*,b_*]),\qquad
2U_\nu(t)-V(t)<C\quad(t\geq0,\ t\notin[a_*,b_*]),
\end{equation}
where $U_\nu(z)=\int\log|z-t|\dd\nu(t)$.
\end{proposition}
\begin{proof}
Consider the function of two endpoints
\[
\mathcal A(a,b)=\frac1\pi\int_0^\pi V(m+\ell\cos\theta)\dd\theta-2\lambda\log\frac{b-a}{4},\qquad 0\leq a<b.
\]
It attains a minimum: $V$ is continuous and bounded below on $[0,\infty)$, and $V(t)=2\pi\sqrt t+O(\log t)$ at infinity. Thus $\mathcal A$ tends to infinity as $b\to\infty$ (on $0\leq\theta\leq\pi/2$ the argument is at least $b/2$), or as $b-a\to0$ with $b$ bounded. The minimum cannot have $a=0$. For fixed $b>0$, the right derivative of the integral term with respect to $a$ tends to $-\infty$ as $a\downarrow0$: indeed $V'(t)\sim-3\pi/(2\sqrt t)$ at zero and its contribution near $\theta=\pi$, multiplied by $(1-\cos\theta)/2$, has divergent negative integral. Away from that endpoint the derivatives are bounded; the logarithmic term has finite derivative. Hence moving $a$ into the interior decreases $\mathcal A$.

Using \eqref{eq:stieltjes}, differentiation of the arcsine average gives
\[
\partial_a\mathcal A=\frac{2B(a)}{b-a},\qquad \partial_b\mathcal A=-\frac{2B(b)}{b-a}.
\]
For instance the arcsine average of $\log(t+s^2)$ is $2\log((\sqrt{a+s^2}+\sqrt{b+s^2})/2)$, whose derivatives give the identities by integration. At the interior minimum both derivatives vanish.

Suppress the stars. Subtracting the endpoint equations gives $\int_0^\infty c(s)/S_s\dd s=0$. Subtracting the linear interpolation of $B(a)$ and $B(b)$ from \eqref{eq:B} then gives
\[
 B(t)=\frac{(t-a)(t-b)}2\int_0^\infty\frac{c(s)}{(t+s^2)S_s}\dd s.
\]
The integral is strictly negative: subtract $1/(t+\alpha^2)$ from $1/(t+s^2)$ in its integrand, using the vanishing integral above. The remaining product with $c(s)$ is negative on both sides of $\alpha$. Thus $B>0$ in $(a,b)$, and $B<0$ outside $[a,b]$ for $t>0$. Integrating \eqref{eq:B} against the arcsine measure gives mass $\lambda$, since its average of $(t+s^2)^{-1}$ is $1/S_s$.

Let $S(z)=\sqrt{(z-a)(z-b)}$, with branch $S(z)\sim z$ at infinity. The arcsine Cauchy transform is $1/S(z)$. Partial fractions and \eqref{eq:B} show, for $z$ off the support and the nonpositive real axis,
\[
 2\int\frac{\dd\nu(t)}{z-t}=V'(z)+\frac{2B(z)}{S(z)},
\]
where $V'$ and $B$ are continued by their integral formulas. Taking real boundary values in $(a,b)$ gives $2U_\nu'=V'$ there (the derivative is a principal value). For $t>b$, the derivative of $2U_\nu-V$ is negative; for $0<t<a$, it is positive, since $S(t)<0$. Continuity at the endpoints and zero gives \eqref{eq:EL}.
\end{proof}

The density in Proposition~\ref{prop:equil} is an explicit characterization of the equilibrium measure of mass $\lambda$ for the external field $V/2$. The two endpoint equations can be solved numerically, giving
\[
a_*\simeq0.00007119512524,\qquad b_*\simeq0.75394961828.
\]
These decimals are not interval-certified and play no role in the proof of existence. The proximity to the rational endpoints in Lemma~\ref{lem:num} explains the effectiveness of that choice.

\begin{theorem}\label{thm:sharp}
For $d_K=h-1$ and fixed $z\in\C\setminus[0,\infty)$, define
\[
C_K(z)=\sup_{\substack{p\ne0\\\deg p\leq d_K}}\frac{|p(z)|^2}{\int_0^\infty |p(t)|^2e^{-KV(t)}\dd t}.
\]
With $I_*=[a_*,b_*]$ as in Proposition~\ref{prop:equil},
\[
\lim_{K\to\infty}K^{-1}\log C_K(z)=2U_\nu(z)-C=2\lambda g_{I_*}(z)+H_V(z).
\]
The same limit holds if the denominator is replaced by the exact scaled moment integral $A_K^{-1}v^*Gv$, with $p(t)=q(K^2t)$ and $q(t)=\sum v_jt^j$.
\end{theorem}
\begin{proof}
The second equality follows from uniqueness of the bounded harmonic Dirichlet solution after subtracting $2\lambda g_{I_*}$: the boundary value of $2U_\nu-C$ is $V$, and the difference is bounded near infinity. The upper limit for the evaluation norm follows from Lemma~\ref{lem:hardy} restricted to $I_*$, and for the exact moment norm also from \eqref{eq:gram} (valid for complex coefficients with absolute squares).

For the reverse bound, choose $d_K$ roots in $I_*$ at quantiles of the probability measure $\nu/\lambda$, and let $p_K$ be the monic polynomial with those roots. Its root counting measure divided by $K$ converges weakly to $\nu$. Thus $K^{-1}\log|p_K(z)|\to U_\nu(z)$ for $z$ outside the positive half-line. Moreover on every compact subset of $[0,\infty)$,
\[
\limsup_{K\to\infty}\sup_t\bigl(2K^{-1}\log|p_K(t)|-V(t)\bigr)\leq C.
\]
To see this, pass to a convergent subsequence of maximizing points and majorize $\log|t-x|$ by the continuous kernel $\max(\log|t-x|,-M)$, then let $M\to\infty$ and apply \eqref{eq:EL}. For large $t$, the root bound gives $2K^{-1}\log|p_K(t)|\leq2\lambda\log(t+b_*)$. Since $V(t)=2\pi\sqrt t+O(\log t)$, this difference is at most $C-1-\sqrt t$ beyond a fixed threshold. Integrating these two bounds yields $\int |p_K|^2e^{-KV}\dd t\leq e^{K(C+o(1))}$.

For the exact moment integral, the scaled density in \eqref{eq:moment} is
\[
\frac{(2\pi)^4}{24}t^2\frac{\prod_{j=1}^N(t+u_j^2)^6}{\prod_{j=1}^K(t+u_j^2)}\sum_{k\geq1}k^4e^{-2\pi kK\sqrt t}.
\]
The errors of the right Riemann sums for $\log(t+s^2)$, after multiplication by $K$, are nonnegative and decreasing in $t$; their values at $t=0$ are $O(\log K)$ by Stirling's formula. Also $\sum_{k\geq1}k^4 e^{-(k-1)x}=O(1+x^{-5})$ for $x>0$. Hence the density is bounded above by $K^{O(1)}(t^2+t^{-1/2})e^{-KV(t)}$ for $t>0$, with constants independent of $t$ and $K$. The preceding compact and tail bounds remain valid with this integrable local factor and polynomial prefactor. This proves the reverse bound for both norms.
\end{proof}

\section{Exact exponential growth of the signed norm}\label{sec:normsharp}
The preceding point-evaluation result can be strengthened to an exact asymptotic for the signed relative norm. Keep the parameters $K=40n$, $N=3n$, $h=37n$, $d_K=h-1$ and the measure $\nu$ and constant $C$ of Proposition~\ref{prop:equil}. Define
\[
\Phi(R)=T(R)+2U_\nu(-R)-C,\qquad R>1.
\]
\begin{theorem}\label{thm:normsharp}
The function $\Phi$ has a unique minimizer $R_*>1$, and
\begin{equation}\label{eq:exactnorm}
\lim_{\substack{K\to\infty\\40\mid K}}\frac1K\log\norm{G^{-1/2}M_KG^{-1/2}}
=\rho_*:=\min_{R>1}\Phi(R).
\end{equation}
In particular, for every $\epsilon>0$ and all sufficiently large $K=40n$, the relative norm lies between $e^{K(\rho_*-\epsilon)}$ and $e^{K(\rho_*+\epsilon)}$. This is an exact exponent for the fixed matrix construction, not a lower bound for the irrationality exponent of $\zeta(5)$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:rho} applied to $I_*$, together with Theorem~\ref{thm:sharp}, gives the upper limit in \eqref{eq:exactnorm} for every $R>1$. For the lower limit use the monic polynomials $p_K(t)=\prod_{i=1}^{d_K}(t-t_{K,i})$ constructed from quantiles of $\nu/\lambda$ in the proof of Theorem~\ref{thm:sharp}. In particular, $t_{K,i}\in I_*$, their counting measures divided by $K$ converge weakly to $\nu$, and, for the real vector $v_K$ defined by $p_K(t)=\sum_{j=0}^{h-1}(v_K)_jK^{2j}t^j$,
\begin{equation}\label{eq:trialgram}
A_K^{-1}v_K^TGv_K\leq\exp(K(C+o(1))).
\end{equation}

Set
\[
 \mathcal F_K(x)=B_K^{\rm rev}(x)\prod_{i=1}^{d_K}(1+t_{K,i}x)^2,
 \qquad \mathcal H_K(x)=(1-x)\mathcal F_K(x).
\]
By Lemma~\ref{lem:positive}, both series have nonnegative coefficients and
\begin{equation}\label{eq:coeff}
 \left|\sum_{j=N+1}^K r_jp_K(-u_j^2)^2\right|=[x^{j_K}]\mathcal F_K(x).
\end{equation}

\medskip\noindent\emph{The limiting saddle point.}
For $0<x<1$ put
\begin{align*}
f(x)={}&6\int_0^\alpha\log(1-s^2x)\dd s-\int_0^1\log(1-s^2x)\dd s\\
 &+2\int\log(1+tx)\dd\nu(t),\qquad \tau=5\alpha+\lambda=\frac{13}{10}.
\end{align*}
Riemann sums and weak convergence of the root measures give $K^{-1}\log\mathcal F_K\to f$, uniformly on compact subintervals of $(0,1)$, also after one or two differentiations. Indeed the integrands and their first two $x$-derivatives are jointly continuous on the relevant compact products, and the root measures have bounded mass. The same convergence holds for $\mathcal H_K$, since the removed term contributes $K^{-1}\log(1-x)$. Also $j_K/K\to\tau$.

Write $D_x=x\,\mathrm d/\mathrm dx$. The function $D_xf(x)$ is strictly increasing, tends to zero as $x\downarrow0$, and tends to infinity as $x\uparrow1$. For an explicit verification split the first two integrals as
\[
5\int_0^\alpha\log\frac{1-s^2x}{1-(\alpha+5s)^2x}\dd s
-\int_{6\alpha}^1\log(1-s^2x)\dd s.
\]
Each log ratio has positive first and second $D_x$-derivatives on $(0,1)$, as is seen from $D_x\log((1-ax)/(1-bx))=bx/(1-bx)-ax/(1-ax)$ for $a<b$. The same holds for $-\log(1-s^2x)$ and $\log(1+tx)$ for positive $s,t$. The unpaired integral has $D_x$-derivative diverging as $x\uparrow1$ by monotone convergence. Consequently there is a unique $x_*\in(0,1)$ with $D_xf(x_*)=\tau$, and $f(x)-\tau\log x$ has its global minimum there. Substitution $x=1/R$ and the mass $\nu(I_*)=\lambda$ give
\begin{equation}\label{eq:saddle}
f(1/R)+\tau\log R=T(R)+2U_\nu(-R).
\end{equation}
Hence $R_*=1/x_*$ is the unique minimizer of $\Phi$.

\medskip\noindent\emph{Coefficient estimate.}
The upper bound $[x^{j_K}]\mathcal F_K\leq \mathcal F_K(x)x^{-j_K}$ holds for every $0<x<1$. For the lower bound fix $x<x_*$ and put $m(x)=D_xf(x)<\tau$. Write $\mathcal H_K(x)=\sum_{j\geq0}b_{K,j}x^j$ and define $Y_K$ by
\[
 \mathbb P(Y_K=j)=\frac{b_{K,j}x^j}{\mathcal H_K(x)}.
\]
Then $\mathbb EY_K/K\to m(x)$ and $\operatorname{Var}Y_K=O(K)$ by the derivative convergence. For $0<\delta<\min(m(x),\tau-m(x))$, Chebyshev's inequality shows that the event $K(m(x)-\delta)\leq Y_K\leq j_K$ has probability $1-o(1)$. Since $\mathcal F_K=\mathcal H_K/(1-x)$, its coefficient is a cumulative sum. Consequently
\[
 [x^{j_K}]\mathcal F_K=\sum_{j\leq j_K}b_{K,j}
 \geq (1-o(1))\mathcal H_K(x)x^{-K(m(x)-\delta)}.
\]
Taking $K^{-1}\log$, then $\delta\downarrow0$ and $x\uparrow x_*$, proves the matching lower bound $f(x_*)-\tau\log x_*$. Thus the coefficient has exactly this exponential rate. No moving saddle point or local limit theorem is needed.

Finally, the absolute Rayleigh quotient at $v_K$, by \eqref{eq:resid}, \eqref{eq:coeff} and \eqref{eq:trialgram}, has lower exponential rate at least $f(x_*)-\tau\log x_*-C$. Taking the supremum over all vectors gives the required lower limit. The upper limit already proved agrees with it by \eqref{eq:saddle}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:normsharp} is independent of numerical root finding and interval quadrature. The minimizing radius can be found from the scalar equation
\[
6\int_0^\alpha\frac{\dd s}{R-s^2}-\int_0^1\frac{\dd s}{R-s^2}
+2\int\frac{\dd\nu(t)}{R+t}=0.
\]
Using the approximate endpoints in Section~\ref{sec:sharp}, ordinary numerical quadrature and scalar minimization give $R_*\simeq 1.06991017$ and $\rho_*\simeq 7.4695829889$. These are numerical illustrations, not two-sided interval enclosures. The certified upper bound in Lemma~\ref{lem:num} also bounds $\rho_*$. Taking $\rho\downarrow\rho_*$ in the arithmetic criterion gives
\[
\mu(\xi)\leq\frac{\lambda\rho_*}{D-\Lambda}\simeq 71.23213094.
\]
The exact expression on the right is an upper bound for $\mu(\xi)$; the displayed decimal is not a certified rounding and no corresponding lower bound for $\mu(\xi)$ follows.
\end{remark}

\section{Quotient-algebra structure and determinant normalization}\label{sec:quotient}
The coefficient form $M_K$ has a useful algebraic description independent of the estimates above. Put
\[
 Q_K=D_K/D_N,\qquad B_K=D_N^5,\qquad
 \mathcal A_K=\mathbb Q[t]/(Q_K),\qquad
 \ell_K(f)=[t^{h-1}](f\bmod Q_K).
\]
The coefficient functional is well defined on the quotient. Lagrange interpolation at the $h$ distinct roots $-j^2$ gives
\[
 \ell_K(f)=\sum_{j=N+1}^K\frac{f(-j^2)}{Q_K'(-j^2)}.
\]
In particular, $\langle f,g\rangle_0=\ell_K(fg)$ is a nondegenerate associative bilinear form: the Gram matrix in the monomial basis is anti-triangular with ones on its anti-diagonal. This is the standard Frobenius pairing on a monogenic finite algebra. By the residue identity for $\mathcal F_X$, the coefficient of $X$ in the original matrix is the form
\[
 \mathcal M_K(f,g)=\ell_K(t^2B_Kfg).
\]
Indeed, the coefficient of $X$ in $\mathcal F_X((t+j^2)^{-1})$ is $j^4$. Let $L_b$ denote multiplication by $b=t^2B_K$ on $\mathcal A_K$. The matrix of $\mathcal M_K$ is the product of the Gram matrix of $\langle\ ,\ \rangle_0$ and $L_b$. Consequently,
\begin{equation}\label{eq:resultant}
 \det M_K=(-1)^{h(h-1)/2}\operatorname{Res}(Q_K,t^2B_K)\ne0.
\end{equation}
This recovers the residue/Vandermonde determinant by a quotient-algebra argument. It also separates the algebraic coefficient form from the positive analytic moment form; it is not an assertion that the relative operator is multiplication in $\mathcal A_K$.

Brown's framework \cite[Sections 3 and 7]{Brown} studies Mellin Gram determinants, transfinite diameter and rational denominator matrices as a means of producing small linear forms. The denominator question in his Section 7.4 has the following elementary answer in the special case of a regular one-parameter affine pencil, if arbitrary rational left and right transformations are allowed.
\begin{proposition}\label{prop:content}
Let $A,B\in M_d(\mathbb Q)$ and $P(X)=\det(A+XB)\not\equiv0$. For a nonzero rational polynomial write $c(P)>0$ for its rational content, so that $P/c(P)$ is a primitive integer polynomial. Then
\[
 \min_{\substack{L,R\in\mathrm{GL}_d(\mathbb Q)\\L(A+XB)R\in M_d(\mathbb Z[X])}}
 |\det L\det R|=c(P)^{-1}.
\]
\end{proposition}
\begin{proof}
The determinant of any admissible transformed pencil is an integer polynomial, so its rational content is a positive integer. This proves the lower bound. If $B$ is invertible, first multiply on the left by $B^{-1}$, then use rational similarity to put $-B^{-1}A$ in rational canonical form. Each companion block of $XI-C$ has rational coefficients only in its final column. If $f_i$ is its monic characteristic polynomial and $d_i$ is its least positive common denominator, multiplying that column by $d_i$ clears the coefficients. The determinant cost is $|\det B|^{-1}\prod_i d_i$. By Gauss's lemma $c(P)=|\det B|\prod_i c(f_i)=|\det B|\prod_i d_i^{-1}$, proving equality. If $B$ is singular, choose an integer $k$ with $A+kB$ invertible and apply this argument to $B+Y(A+kB)$. Translation by $k$ and coefficient reversal (with padding to degree $d$) preserve rational content; the same constant left and right matrices clear the original pencil on reversing these operations.
\end{proof}
Writing $G_K(X)=A_K^{(0)}+XM_K$, let $H_K(X)=\det(XI+M_K^{-1}A_K^{(0)})$ and let $\operatorname{den}(H_K)$ be its least positive common denominator. Equations \eqref{eq:resultant} and Proposition~\ref{prop:content} give the optimal determinant cost for clearing this pencil as
\[
 \frac{\operatorname{den}(H_K)}{ |\operatorname{Res}(Q_K,t^2B_K)|}.
\]
This identity is exact at each $K$. It does not estimate the prime-adic valuations of $\operatorname{den}(H_K)$, nor does it improve the arithmetic exponent $\Lambda$ in the preceding theorems. The normalization result concerns two-sided rational transformations and does not assert an analogous optimum for congruence transformations or multivariate pencils. Neither the proposition nor the quotient-algebra observation is used in the analytic norm proof.

\section{Scope of the optimization}
The table compares the reported bounds in the cited preprints with the two transfers proved here.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Method & $\Lambda$ & $D$ & $\rho$ & Upper bound\\
\midrule
Fauzan & 1.31758 & 1.36699 & 13.866 & 260\\
Giraudin & 1.31758 & 1.36699 & 9.09 & 171\\
Litsey & 1.288003 & 1.38500086 & 9.07427 & 87\\
Positive-coefficient bound & 1.288003 & 1.38500086 & 7.469585 & 71.2322\\
Combined bound & 1.288003 & 1.3854176085 & 7.469585 & 70.9275\\
\bottomrule
\end{tabular}
\end{center}

Theorem~\ref{thm:sharp} shows that replacing the full Hardy kernel by the exact weighted polynomial evaluation kernel cannot lower the exponent at the equilibrium interval. Also, a pointwise smaller auxiliary weight $e^{-K\widetilde V}\leq e^{-KV}$ forces $\widetilde V\geq V$ and hence $H_{\widetilde V}\geq H_V$ on any fixed interval. Such a replacement alone cannot improve Lemma~\ref{lem:hardy}.

Theorem~\ref{thm:normsharp} shows that no estimate of this same relative norm can improve its limiting exponential rate. An improvement in the irrationality exponent must therefore change the arithmetic/decay constants, use more than the operator norm, or alter the matrix construction.

Litsey's Remark 8.6 reports a numerical estimate for the optimal determinant decay constant. Kadlec's subsequent reported bound is used in Theorem~\ref{thm:kadlec}. Independently certifying the optimal decay constant or improving the arithmetic normalization is a separate task; no such new certificate is claimed here.

\section*{Computational verification and AI disclosure}
\noindent\textbf{Computational verification.} The numerical bound is certified using \texttt{mpmath} 1.3.0 interval arithmetic. The Python script is \path{anc/zeta5_contour_verified.py}. Its output is supplied in \path{anc/verification.log}. Kadlec's computational certificate for the improved determinant decay estimate has not been independently reproduced.

\medskip
\noindent\textbf{AI disclosure.} This work was developed primarily through iterative mathematical investigations using OpenAI ChatGPT, under the direction of the author. AI was extensively used in developing mathematical arguments, constructing proofs, searching the literature, writing the manuscript, and implementing the numerical certificate.

\end{document}